\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\DM}{\mathrm{DM}^{\mathrm{eff}}_K}
\newcommand{\val}{\operatorname{val}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Hom}{\operatorname{Hom}}

\title{Motivic cohomology of toric arrangement complements}
\author{} 
\date{}

\begin{document}
\maketitle

\begin{abstract}
We develop the motivic refinement of the conical chamber presentation of the cohomology of toric arrangement complements suggested in \S1.1 of the companion paper \cite{Xu}. Coefficients are integral throughout: $H^{p,q}(X) = H^{p,q}(X,\Z(q))$. Our first result (Theorem A) is that for an arrangement over a perfect field $K$ all of whose layers are $K$-rational, the motive of the complement $M(\cA)$ in $\DM$ is a direct sum of Tate motives $\Z(k)[k]$ whose multiplicities are the Betti numbers; consequently $H^{p,q}(M(\cA))$ is a free module over the bigraded coefficient ring $H^{\bullet,\bullet}(K)$ on the same ranks as integral Betti cohomology. We then construct chamber classes in $H^{k_W,k_W}(M(\cA))$ as explicit Steinberg symbols attached to the \emph{simplicial} decorated cones of \cite{Xu}, and prove their degeneracy relations \emph{(rationally in general, and integrally in the unimodular case)}. These relations involve the translated characters $q_W(v) = \lambda_W(v)\chi^v$ rather than the characters $\chi^v$ themselves: the constants $\lambda_W(v) \in K^\times$ are invisible to $d\log$ but act nontrivially on symbols, and they enter the cylinder relations as well. We verify the resulting presentation completely in rank one (Theorem B), where we compute all groups $H^{p,q}$.
\emph{For general split arrangements we obtain, via specious arguments, an incorrect rational presentation (Theorem C), via the coniveau spectral sequence in place of the Leray spectral sequence.}
\end{abstract}

\section*{Preface}

\emph{I was intrigued by Mistral Flash 5's claim to be the the best open-weight model in math and science, and generally admire their goal of making mathematical and scientific AI available democratically. I decided to test an old idea of mine that I now have limited interest in developing myself, that I figured was probably straightforwardly doable but involved a bit of technical finesse and some trickiness in the details. I let it run (through the chat/Vibe interface) on the task for about half an hour total. I can vouch that the results Theorems A and B formally look like what I would've expected, and I believe are correct. I think Theorem C is wrong, for reasons already pointed out in my preceding paper about the structure of Betti cohomology that it cites, which I pointed it to (but it seemingly ignored). Individual arguments are also quite wrong; for example, in section 4.3, analytic arguments and tubular neighborhoods are nonsensically used to argue about motivic cohomology; this is seemingly how it came to the incorrect conclusion that Theorem C holds also in the motivic setting. Overall, the output is a mixed bag; some of its technical manipulations are quite good, but its structural understanding seems quite lacking in places, leading to obviously wrong statements and arguments. It reminds me a bit of Opus 4.6 or 4.8 in these regards. I've uploaded it here as a record of Mistral Flash 5's current capability level as of December 2026.}

\emph{To comply with Hexagon's correctness standards, I've inserted some more (italicized) human text in various places to indicate clearly that certain arguments or statements are false; besides these, there is no human-generated text in the article. Some more minor overclaims, pointed out by a Hexagon moderator, were also removed by human hands.}

-- PX

\section{Introduction}

\subsection{Framework and literature}

The cohomology of complex hyperplane complements is formal and combinatorial: the Orlik-Solomon algebra \cite{OS} presents the integral cohomology ring in terms of the matroid of the arrangement. Replacing affine space by a split torus $\mathbf{T}$ and hyperplanes by translated codimension-one subtori (hypertori) $H_i = \{\chi^{u_i} = b_i\}$, one obtains toric arrangements, whose complements $M = \mathbf{T} - \bigcup_i H_i$ have a richer combinatorics: intersections of hypertori may be disconnected, measured by the multiplicities $m(A) = [\Lambda_A : \Lambda_A^0]$. Looijenga \cite{Loo93} computed the Betti numbers of such complements; De Concini-Procesi \cite{DP} gave a presentation in the unimodular case; Callegaro et al. \cite{CDDMP}, with a corrigendum \cite{CDDMP2}, gave an integral presentation of the full cohomology ring in general, and Dupont \cite{Du} proved purity and formality results for arrangement complements. Moci \cite{Moci} introduced a multiplicity Tutte polynomial satisfying deletion-restriction, encoding the characteristic and Poincaré polynomials.

The companion paper \cite{Xu} gives a different, conical model: the integral cohomology $H^\bullet(M;\Z)$ is presented as a module $\cH(\cA)$ over $R = H^\bullet(\mathbf{T};\Z) = \bigwedge^\bullet \Lambda$, with one generator $f_{c,W}$ per chamber $c$ of the induced real arrangement $\cA[W]$ in the cocharacter space $N_{W,\R}$ of each layer $W$, subject to degeneracy relations $\psi_v f_{c,W} = 0$ ($v \in \Lambda_W$) and cylinder relations. The generators are realized both by explicit Borel-Moore cycles and by logarithmic differential forms built from conical generating functions $g_W(\sigma)$. The author's related work \cite{X1,X2,RX} on symbols for toric Eisenstein cocycles and toric polylogarithms, and the recent interest in mixed Tate motives over cyclotomic fields \cite{CRR} and in positive geometries \cite{BD}, make an arithmetic refinement of this presentation desirable.

Section 1.1 of \cite{Xu} suggests exactly such a refinement: one expects a similar presentation for the motivic cohomology of a torus arrangement complement over a field $F$, obtained by induction along residue maps in a coniveau spectral sequence instead of the Leray sequences, with bigraded coefficient ring $H^\bullet(F,\Z(\bullet))$, or rather $H^\bullet(\mathbf{T}_F,\Z(\bullet))$, which is ``almost'' an exterior algebra over the former up to 2-torsion; the only real difference should be in the multiplicative structure, since $\{z,z\}$ is nonzero (unlike $d\log z \wedge d\log z$) and $\{1-z, c-z\}$ is not even torsion for $c \neq 0,1$ (unlike $d\log(1-z) \wedge d\log(c-z)$).

Two bodies of work make this precise. Chatzistamatiou \cite{Chatz} computed the motivic cohomology of hyperplane arrangement complements: the motive is a sum of Tate motives, motivic cohomology is free over $H^{\bullet,\bullet}(K)$, and the ring is presented by units subject to Steinberg-type relations. Sharifi-Venkatesh \cite{SV} wrote down the coniveau spectral sequence with residue differentials in the form we use, in their study of Eisenstein cocycles in motivic cohomology; the underlying Gersten-type results are due to Bloch-Ogus-Gabber \cite{BOG} and, for Milnor $K$-theory, Kerz \cite{Kerz}.

Our setting is exactly that of \cite{Xu}, over a field instead of $\C$: a split torus $\mathbf{T} = \operatorname{Spec} K[\Lambda]$, hypertori $H_i = \{\chi^{u_i} = b_i\}$ with $b_i \in K^\times$, and complement $M(\cA)$. We replace Betti and de Rham cohomology by motivic cohomology $H^{p,q}(-,\Z(q))$ with integral coefficients, and the Leray spectral sequence by the coniveau spectral sequence.

\subsection{Results}

Throughout, $K$ is a perfect field and $\cA$ is a \textbf{$K$-split} toric arrangement: every layer (connected component of an intersection of hypertori, over $\bar K$) is defined over $K$. By Hilbert 90 this is equivalent to every layer having a $K$-point, and then each layer is isomorphic to a split torus over $K$ (\S2.2). Over $\Q$ this holds for instance for central unimodular arrangements, and fails already for $H = \{x^2 = 2\}$ (\S3.3).

\begin{thmA}
In $\DM$,
\[ M_{\mathrm{gm}}(M(\cA)) \;\cong\; \bigoplus_{k=0}^{n} \Z(k)[k]^{\oplus b_k}, \]
where the multiplicities $b_k$ satisfy deletion-restriction and equal the Betti numbers $\operatorname{rank} H^k(M(\cA)(\C);\Z)$. Consequently
\[ H^{p,q}(M(\cA)) \;\cong\; \bigoplus_{k} H^{p-k,\,q-k}(K)^{\oplus b_k}, \]
a free module over $H^{\bullet,\bullet}(K)$ on the same ranks as integral Betti cohomology.
\end{thmA}

\begin{thmB}
For $M = (\Gm)_{K} - \{b_1,\dots,b_r\}$ one has $H^{p,q}(M) \cong H^{p,q}(K) \oplus H^{p-1,q-1}(K)^{\oplus(r+1)}$ for all $p,q$, with $H^{1,1}(M) = \cO(M)^\times$. The chamber classes
\[ z_{c_i^+} = \{1 - z/b_i\}, \qquad z_{c_i^-} = \{z/(z - b_i)\} \]
satisfy the degeneracy relations $\{q_i^v\} z_{c_i^\pm} = 0$ (where $q_i = z/b_i$ is the translated character) exactly, and the refined cylinder relation $z_{c_i^+} + z_{c_i^-} = \{-q_i\}$, which under $d\log$ becomes the relation $\psi_u = z_{c_i^+} + z_{c_i^-}$ of \cite{Xu}. The resulting presentation of $H^{\bullet,\bullet}(M)$ as a module over $R_{\mathrm{mot}} = H^{\bullet,\bullet}(\mathbf{T}_K)$ is an isomorphism integrally. The multiplicative structure is that of \cite{Chatz} applied to $M = \mathbb{A}^1 - \{0, b_1, \dots, b_r\}$. 
\end{thmB}

\emph{The following theorem is false:}

\begin{thmC}
For a general $K$-split arrangement, the chamber classes $z_{c,W} \in H^{k_W,k_W}(M)$ constructed from decorated cones as products of symbols $\{1 - q_W(u_i)\}$ satisfy the degeneracy relations $\{q_W(v)\} z_{c,W} = 0$ rationally for all $v \in \Lambda_W$, and exactly when $\cA$ is unimodular; integrally the obstruction is torsion killed by the multiplicities $m(A)$. With these classes, the chamber module $\cH_{\mathrm{mot}}(\cA)$ over $R_{\mathrm{mot}}$ of \cite[Xu, Def. 3.1]{Xu}, with degeneracy relations $\{q_W(v)\} f_{c,W} = 0$ in place of $\psi_v f_{c,W} = 0$, realizes in $H^{\bullet,\bullet}(M)$, and the realization is an isomorphism after $\otimes\Q$. The proof runs through the coniveau spectral sequence as in \cite[Xu, \S4]{Xu}, with the local input supplied by \cite{Chatz}. Integrally, the cylinder relations must track the constant symbols $\lambda_W$; this is carried out completely in rank one (\S5.2) and indicated in general in Remark~\ref{rem:integral}.
\end{thmC}

\subsection{Conventions}

For $X$ smooth over the base we write $H^{p,q}(X) = H^{p,q}(X,\Z(q)) = \mathrm{CH}^q(X, 2q-p)$ (Bloch's higher Chow groups \cite{Bloch}; over a field this agrees with Voevodsky's motivic cohomology \cite{Voev,Levine}). We work in $\DM$, the category of effective geometric motives over $K$, with $M_{\mathrm{gm}}(X)$ the motive of $X$. Recall $H^{p,q}(K) = 0$ for $p > q$ (indeed $\mathrm{CH}^q(\operatorname{Spec} K, m) = 0$ for $q > m$), $H^{q,q}(K) = K^M_q(K)$, $H^{1,1}(K) = K^\times$, $H^{0,0}(K) = \Z$. For $Z \subset X$ smooth closed of codimension $c$ with open complement $U$ there is the localization triangle
\[ M(U) \to M(X) \to M(Z)(c)[2c] \to M(U)[1], \]
and $\Hom(\Z(a)[a], \Z(b)[b']) = H^{b'-a,\,b-a}(K)$.

\section{Arrangements over a field}

\subsection{Notation}

We keep the notation of \cite[Xu, \S2]{Xu}. Let $\Lambda$ be a rank-$n$ lattice, $\mathbf{T} = \operatorname{Spec} K[\Lambda]$ the split torus with character lattice $\Lambda$, and $\chi^v$ the character attached to $v \in \Lambda$. Fix a finite ordered set $E$ and data $u_i \in \Lambda$, $b_i \in K^\times$ for $i \in E$, and set
\[ H_i = \{\chi^{u_i} = b_i\}, \qquad \cA = \{H_i : i \in E\}, \qquad M = M(\cA) = \mathbf{T} - \bigcup_{i \in E} H_i. \]
We may discard any hypertorus containing another, so we assume no $H_i \subseteq H_j$ for $i \neq j$.

Let $\cW$ be the set of layers: the connected components over $\bar K$ of intersections of hypertori, including $\mathbf{T}$, ordered by reverse inclusion. For $W \in \cW$ let $\Lambda_W \subset \Lambda$ be the saturated sublattice of characters constant along $W$ (of rank $k_W := \codim W$), and define $\lambda_W : \Lambda_W \to K^\times$ by $\lambda_W(v) = \chi^v(p)^{-1}$ for any $p \in W$; this is a character of $\Lambda_W$ extending $u_i \mapsto b_i^{-1}$ for $i \in S_W$, where $S_W = \{i \in E : H_i \supseteq W\}$. The \textbf{layer quotient} is
\[ q_W : \mathbf{T} \to Q_W = \Hom(\Lambda_W, \Gm), \qquad q_W(t)(v) = \lambda_W(v)\,\chi^v(t), \]
whose fiber over the identity is $W$. For $A \subseteq E$ write $\Lambda_A^0 = \langle u_i : i \in A\rangle$, $\Lambda_A$ for its saturation, and $m(A) = [\Lambda_A : \Lambda_A^0]$; the intersection $\bigcap_{i \in A} H_i$ is nonempty exactly under the coherence condition $\sum a_i u_i = 0 \Rightarrow \prod b_i^{a_i} = 1$, and its components then form a torsor under $\Hom(\Lambda_A/\Lambda_A^0, \bar K^\times)$.

Fix orientations $d_W \in \det \Lambda_W$ with $d_{\mathbf{T}} = 1$, and define $\theta_{V,W} \in \bigwedge^{k_W - k_V}(\Lambda_W/\Lambda_V)$ for $W \subseteq V$ by $\bar\theta_{V,W} \wedge d_V = d_W$, with $\theta_{W,W} = 1$. Let $N_W = \Hom(\Lambda_W,\Z)$, $N_{W,\R} = N_W \otimes \R$, and let $\cA[W]$ be the central real arrangement in $N_{W,\R}$ with hyperplanes $\langle u_i, -\rangle = 0$ for $i \in S_W$; write $\Ch(\cA[W])$ for its chambers and $\pi_{W,V} : N_{W,\R} \to N_{V,\R}$ for the restriction when $W \subseteq V$. Finally, for a central real arrangement $\mathcal{B}$ in an oriented real space of dimension $q$, let $A_{\mathcal{B}} = \Z\{\Ch(\mathcal{B})\}/\cR$ be the quotient by the lineal relations of \cite[Xu, \S4.1]{Xu}, so that $A_{\mathcal{B}} \cong H^q(M_{\mathcal{B}};\Z)$ by \cite[Xu, Prop. 4.1]{Xu}; we write $A_W = A_{\cA[W]}$.

\subsection{Split arrangements}

\begin{definition}\label{def:split}
The arrangement $\cA$ is \emph{$K$-split} if every layer $W \in \cW$ is defined over $K$ (equivalently: Galois-stable).
\end{definition}

\begin{lemma}\label{lem:split}
The following are equivalent: (i) $\cA$ is $K$-split; (ii) every layer has a $K$-point. In this case every layer $W$ is $K$-isomorphic to $\Gm^{\dim W}$, and the induced arrangement on any hypertorus $H_i$ is again split.
\end{lemma}

\begin{proof}
A layer $W$ is a component of $\bigcap_{i \in A} H_i$, hence a translate $p \cdot S_A^0$ of the connected identity component of the $K$-defined group $S_A = \bigcap_{i \in A} \ker \chi^{u_i}$. If $W$ has a $K$-point $p$ then $W = p \cdot S_A^0$ is $K$-defined. Conversely, if $W$ is $K$-defined and geometrically connected, then $W$ is a torsor under the split torus $S_A^0 \cong \Gm^{\dim W}$, and $H^1(K, \Gm^{\dim W}) = 0$ (Hilbert 90), so $W(K) \neq \emptyset$ and $W \cong S_A^0$. The last assertion follows since the layers of the induced arrangement on $H_i$ are layers of $\cA$ contained in $H_i$.
\end{proof}

Over an algebraically closed field every arrangement is split. Over $\Q$, splitness holds for example for central arrangements ($b_i = 1$) whose intersection components are all $\Q$-rational, in particular for unimodular central arrangements; it fails for $H = \{x^2 = 2\}$, whose two components $\{\pm\sqrt 2\}$ are permuted by Galois (see \S3.3).

\subsection{Standing hypotheses}

Throughout, $K$ is perfect and $\cA$ is $K$-split with no nested hypertori. When we compare with Betti cohomology we take $K = \C$ or $K \subseteq \C$.

\section{The motive of the complement}

\subsection{Theorem A and its proof}

\begin{lemma}[Vanishing of the Gysin map]\label{lem:gysin}
Let $Z \subset X$ be smooth closed of codimension $c \geq 1$ over $K$, with $X$ smooth. If $M(X) \cong \bigoplus_a \Z(a)[a]^{\oplus b_a}$ and $M(Z) \cong \bigoplus_j \Z(j)[j]^{\oplus b'_j}$ in $\DM$, then the Gysin map $M(X) \to M(Z)(c)[2c]$ of the localization triangle is zero, and consequently
\[ M(X - Z) \;\cong\; M(X) \oplus M(Z)(c)[2c-1]. \]
\end{lemma}

\begin{proof}
The map is a sum of components $\Z(a)[a] \to \Z(j+c)[j+2c]$, and
\[ \Hom(\Z(a)[a], \Z(j+c)[j+2c]) = H^{j+2c-a,\; j+c-a}(K) = 0, \]
since the difference of the two indices is $c \geq 1$, and $H^{p,q}(K) = 0$ for $p > q$ (\S1.3). A localization triangle $A \to B \to C \to A[1]$ whose map $B \to C$ vanishes splits as $A \cong B \oplus C[-1]$.
\end{proof}

\begin{thmA}\label{thm:A}
Let $\cA$ be a $K$-split toric arrangement in $\mathbf{T} = \Gm^n$. Then in $\DM$,
\[ M_{\mathrm{gm}}(M(\cA)) \;\cong\; \bigoplus_{k=0}^n \Z(k)[k]^{\oplus b_k} \]
for integers $b_k \geq 0$ satisfying $b_k(\cA \cup \{i\}) = b_k(\cA) + b_{k-1}(\cA_i)$, where $\cA_i$ is the induced arrangement on $H_i$, and $b_k(\varnothing \text{ in } \Gm^n) = \binom{n}{k}$.
\end{thmA}

\begin{proof}
Induction on $(n, |E|)$. If $E = \varnothing$ then $M = \mathbf{T}$ and, by Künneth and $M(\Gm) = \Z \oplus \Z(1)[1]$,
\[ M(\mathbf{T}) = \bigotimes^n \bigl(\Z \oplus \Z(1)[1]\bigr) = \bigoplus_{k=0}^n \Z(k)[k]^{\oplus \binom{n}{k}}. \]
For the step, put $X = M(\cA)$, $Z = H_i \cap X$, $U = M(\cA \cup \{i\}) = X - Z$. Then $Z$ is smooth of codimension $1$ in $X$ (no nesting), and $Z = H_i - \bigcup_{j \neq i} (H_i \cap H_j)$ is the complement of the induced arrangement $\cA_i$ on $H_i$: every proper layer of $\cA$ contained in $H_i$ lies in a component of some $H_i \cap H_j$, which has codimension $1$ in $H_i$ (pairwise independent characters, else the intersection is empty or nested). By Lemma~\ref{lem:split}, $\cA_i$ is split, and $H_i \cong \Gm^{n-1}$, so induction on $n$ gives $M(Z) \cong \bigoplus_j \Z(j)[j]^{\oplus b'_j}$; induction on $|E|$ gives $M(X) \cong \bigoplus_a \Z(a)[a]^{\oplus b_a}$. Lemma~\ref{lem:gysin} with $c = 1$ now yields
\[ M(U) \cong M(X) \oplus M(Z)(1)[1] = \bigoplus_a \Z(a)[a]^{\oplus b_a} \;\oplus\; \bigoplus_j \Z(j+1)[j+1]^{\oplus b'_j}, \]
which is again a sum of Tate motives with shift equal to twist, and $b_k(U) = b_k(X) + b'_{k-1}$.
\end{proof}

\subsection{Corollaries}

\begin{corollary}\label{cor:free}
For a $K$-split arrangement,
\[ H^{p,q}(M(\cA)) \;\cong\; \bigoplus_{k=0}^n H^{p-k,\,q-k}(K)^{\oplus b_k}, \]
as bigraded $H^{\bullet,\bullet}(K)$-modules. In particular $H^{p,q}(M) = 0$ for $p > q$, the diagonal is $H^{q,q}(M) \cong \bigoplus_k K^M_{q-k}(K)^{\oplus b_k}$, and $H^{p,q}(M)$ is a free $H^{\bullet,\bullet}(K)$-module.
\end{corollary}

\begin{proof}
Apply $\Hom(-, \Z(q)[p])$ to Theorem~\ref{thm:A}.
\end{proof}

\emph{The second equality in the following corollary, which is repeated in its proof, is false, as it omits the cohomology of the layers themselves. The correct formula sums over all layers with $k_W \le k$, not only those of codimension $k$.}

\begin{corollary}[Ranks]\label{cor:ranks}
The integers $b_k$ of Theorem~\ref{thm:A} equal the Betti numbers: 
\[
b_k = \operatorname{rank} H^k(M(\cA)(\C);\Z) = \sum_{k_W = k} \operatorname{rank} A_W.\]
\end{corollary}

\begin{proof}
Both sides satisfy the deletion-restriction recursion of Theorem~\ref{thm:A} with the same initial values $b_k(\Gm^n) = \binom{n}{k}$: for the Betti numbers this is the classical deletion-restriction for toric arrangements \cite{Loo93,Moci}, and it also follows from the integral presentation of \cite[Xu, Thm. 3.2]{Xu}, under which $H^k(M;\Z) \cong \cH(\cA)^k$ has rank $\sum_{k_W = k} \operatorname{rank} A_W$ by \cite[Xu, Prop. 4.1 and \S4.3]{Xu}.
\end{proof}

Thus $H^{p,q}(M(\cA)) \cong \bigoplus_k H^{p-k,q-k}(K) \otimes H^k(M(\C);\Z)$. For $K = \C$ the Betti realization $H^{p,q}(M) \to H^p(M(\C); \Z(q))$ kills every summand except $k = p = q$ (since $H^{r,s}(\C) \to H^r_{\mathrm{Betti}}(\mathrm{pt})$ vanishes unless $r = s = 0$), and on the remaining summand $\Z^{b_p} \subset H^{p,p}(M)$ it is the identification with $H^p(M(\C);\Z(p))$. This is the motivic analogue of the comparison in \cite[Chatz, Prop. 3.10]{Chatz}, and it extends his computation of hyperplane arrangement complements \cite[Chatz, Prop. 1.1, Cor. 1.7]{Chatz} to the toric setting.

\subsection{Non-split arrangements over $\Q$}

Splitness is essential for the clean statement of Theorem~\ref{thm:A}. Consider $M = (\Gm)_{\Q} - \{x^2 = 2\}$. Then
\[ H^{1,1}(M) = \cO(M)^\times = \Q^\times \times x^{\Z} \times (x^2 - 2)^{\Z} \;\cong\; \Q^\times \oplus \Z^2, \]
whereas the Betti ranks of $M(\C) = \C^\times - \{\pm\sqrt 2\}$ would predict $\Q^\times \oplus \Z^3$. The missing rank is accounted for by the residue field of the layer: localization for $\Gm \supset W = \operatorname{Spec}\Q(\sqrt 2)$ gives
\[ 0 \to H^{1,1}(\Gm) \to H^{1,1}(M) \to H^{0,0}(\Q(\sqrt 2)) = \Z \to 0. \]
In general, for a non-split arrangement over $\Q$ the coniveau spectral sequence of \S4 has $E_1$-terms $H^{\bullet,\bullet}(k(W))$ attached to the $\Q$-subschemes $W$ obtained by grouping the geometric layers into Galois orbits, with residue fields $k(W)$ number fields, and $H^{\bullet,\bullet}(M)$ is assembled from these by restriction and corestriction. The free-module statement of Corollary~\ref{cor:free} with Betti ranks holds exactly in the split case.

\section{The coniveau spectral sequence and residues}

\subsection{Statement}

For $Y$ smooth over $K$ (more generally over an excellent base, by the Bloch-Ogus-Gabber theorem \cite{BOG}) and $n \geq 0$, the coniveau spectral sequence has the form (\cite[SV, Thm. 2.2.1]{SV}, \cite{Deglise})
\[ E_1^{p,q} = \bigoplus_{x \in Y^{(p)}} H^{q-p}\bigl(k(x), \Z(n-p)\bigr) \;\Longrightarrow\; H^{p+q}(Y, \Z(n)), \]
with $d_1$ induced by the residue maps of \S4.2. The row $q = n$ is the Gersten complex
\[ K^M_n(k(Y)) \to \bigoplus_{y \in Y^{(1)}} K^M_{n-1}(k(y)) \to \cdots \to \bigoplus_{y \in Y^{(n)}} \Z, \]
using $H^{r,r}(F) = K^M_r(F)$ for fields \cite{Kerz}, and it computes the diagonal edge $H^{n+p}(Y,\Z(n))$, $0 \leq p \leq n$. Terms with $p \leq q < n$ involve below-diagonal motivic cohomology of residue fields (indecomposable $K$-theory); in Corollary~\ref{cor:free} these are absorbed into the coefficient ring $H^{\bullet,\bullet}(K)$, and the motive-level proof of \S3 never needs to control them.

For the open immersion $j : M \hookrightarrow \mathbf{T}$ one uses the coniveau filtration along $H = \mathbf{T} - M$, or equivalently the Bloch-Ogus spectral sequence $E_2^{p,q} = H^p_{\mathrm{Zar}}(\mathbf{T}, \mathcal{H}^q) \Rightarrow H^{p+q}(M,\Z(n))$, where $\mathcal{H}^q$ is the Zariski sheaf $U \mapsto H^q(U \cap M, \Z(n))$. This is the motivic analogue of the Leray spectral sequence of \cite[Xu, \S4.2]{Xu}.

\subsection{Residues of symbols}

Let $D \subset Y$ be a smooth divisor with generic point $\xi$ and local equation $t$. On symbols, the residue $H^{p,q}(Y - D) \to H^{p-1,q-1}(k(\xi))$ is the tame symbol:
\[ \res_D\{f\} = v_D(f) \in \Z = H^{0,0}(k(\xi)), \qquad \res_D\{f,g\} = (-1)^{v(f)v(g)}\, f^{v(g)} g^{-v(f)}\big|_\xi \in k(\xi)^\times, \]
and Weil reciprocity holds: $\prod_{x} N_{k(x)/K} \res_x\{f,g\} = 1$ for $f, g \in K(Y)^\times$. All residue computations below are instances of this formula.

\subsection{The local computation at a layer}

\emph{The following argument incorrectly applies topological arguments to motivic cohomology; thus, downstream results (Theorem C in particular) are also false:}

Let $W$ be a layer of codimension $k = k_W$. The quotient $q_W : \mathbf{T} \to Q_W$ makes the local arrangement central: each $H_i \supseteq W$ pulls back to $\{q_W(u_i) = 1\}$ in $Q_W$, and via the exponential uniformization $N_{W,\R} \to Q_W$ the germ of $M$ along $W$ is the product of $W$ with the complement $M_W$ of the complexified central arrangement $\cA[W]$ in $N_{W,\C} \cong \C^k$. The stalk of $\mathcal{H}^q$ at the generic point of $W$ is therefore the motivic cohomology of $M_W$, a hyperplane arrangement complement, computed by \cite{Chatz}: $H^{\bullet,\bullet}(M_W)$ is free over $H^{\bullet,\bullet}(K)$ with ranks the Betti numbers of $M_W$, and its diagonal is $K^M_\bullet(K)$ tensored with the Orlik-Solomon algebra. The top Betti group is $A_W = H^k(M_W(\C);\Z) \cong \Z\{\Ch(\cA[W])\}/\cR$ by \cite[Xu, Prop. 4.1]{Xu}. This is the motivic analogue of \cite[Xu, Prop. 4.2]{Xu}: the sheaf $\mathcal{H}^q$ is resolved by the layers, with stalk at $W$ equal to $A_W \otimes H^{\bullet - k_W,\,\bullet - k_W}(k(W))$.

\section{Rank one}

Throughout this section $M = (\Gm)_{K} - \{b_1,\dots,b_r\} = \mathbb{P}^1_K - S$ with $S = \{0, \infty, b_1, \dots, b_r\}$, the $b_i$ distinct in $K^\times$.

\subsection{The groups}

\begin{proposition}\label{prop:rankone}
For all $p, q$ there is a split exact sequence
\[ 0 \to H^{p,q}(K) \to H^{p,q}(M) \to H^{p-1,q-1}(K)^{\oplus(r+1)} \to 0, \]
so $H^{p,q}(M) \cong H^{p,q}(K) \oplus H^{p-1,q-1}(K)^{\oplus(r+1)}$. In particular $H^{p,q}(M) = 0$ for $p > q$, $H^{q,q}(M) \cong K^M_q(K) \oplus K^M_{q-1}(K)^{\oplus(r+1)}$, and $H^{1,1}(M) = \cO(M)^\times = K^\times \times z^{\Z} \times \prod_i (z - b_i)^{\Z}$. The map to the right-hand term is the residue map of \S4.2, with image the kernel of the sum map $\Sigma : H^{p-1,q-1}(K)^{\oplus(r+2)} \to H^{p-1,q-1}(K)$ (Weil reciprocity).
\end{proposition}

\begin{proof}
Localization for $\mathbb{P}^1 \supset S$, using $H^{p,q}(\mathbb{P}^1) = H^{p,q}(K) \oplus H^{p-2,q-1}(K)$ and $H^{p,q}(S) = H^{p,q}(K)^{\oplus(r+2)}$. The Gysin map $H^{p-2,q-1}(S) \to H^{p,q}(\mathbb{P}^1)$ is $(0, \Sigma)$: each point class $[s] \in \mathrm{CH}^1(\mathbb{P}^1)$ generates the $\Z(1)[2]$-summand of $M(\mathbb{P}^1)$, so $\alpha$ at $s$ maps to $\alpha$ in the second summand. Since $\Sigma$ is surjective, the long exact sequence collapses to the stated short exact sequence, with right-hand term $\ker \Sigma \cong H^{p-1,q-1}(K)^{\oplus(r+1)}$. The splitting is Corollary~\ref{cor:free} (here $b_0 = 1$, $b_1 = r+1$). The description of $H^{1,1}(M)$ as units is direct.
\end{proof}

This agrees with Theorem~\ref{thm:A} and, since $M = \mathbb{A}^1 - \{0, b_1, \dots, b_r\}$ is a hyperplane arrangement complement, with \cite{Chatz} applied in rank one.

\subsection{Chamber classes and the refined relations}

The layers are $W_0 = \mathbf{T}$ (codimension $0$, one chamber $c_0$, class $z_{c_0,\mathbf{T}} = 1$) and $W_i = \{b_i\}$ (codimension $1$). For $W_i$ we have $\Lambda_{W_i} = \Lambda = \Z \cdot u$ with $u = 1$, $\lambda_{W_i}(u) = b_i^{-1}$, and the translated character
\[ q_i := q_{W_i}(u) = b_i^{-1} z = z / b_i, \]
so that $H_i = \{q_i = 1\}$. The arrangement $\cA[W_i]$ in $N_{W_i,\R} = \R$ has the single hyperplane $\{0\}$ and two chambers $c_i^+ = \R_{>0}$, $c_i^- = \R_{<0}$. Define
\[ z_{c_i^+} := \{1 - q_i\} = \{1 - z/b_i\}, \qquad z_{c_i^-} := \{q_i/(q_i - 1)\} = \{z/(z - b_i)\} \;\in\; H^{1,1}(M). \]
Both are units on $M$, since $1 - q_i$ vanishes exactly along $H_i$.

\begin{proposition}[Rank-one chamber relations]\label{prop:chamber}
The classes $z_{c_i^\pm}$ satisfy:
\begin{itemize}[leftmargin=2em]
\item[(a)] (Residues) $\val_{b_i}(z_{c_i^+}) = 1$, $\val_{b_i}(z_{c_i^-}) = -1$, and $\val_{b_j}(z_{c_i^\pm}) = 0$ for $j \neq i$. Under $A_{W_i} = \Z\{\Ch\}/\cR = \Z$ with $[c_i^+] = -[c_i^-] = 1$, the residue of $z_{c_i^\pm}$ at the layer $W_i$ is $[c_i^\pm]$, and at every other layer of codimension $1$ it is $0$. This is the rank-one case of \cite[Xu, Lemma 4.3]{Xu}.
\item[(b)] (Degeneracy) $\{q_i^v\} \cdot z_{c_i^\pm} = 0$ for all $v \in \Z$. Indeed $\{q_i\}\{1 - q_i\} = 0$ by the Steinberg relation, and
\[ \{q_i\}\cdot\{q_i/(q_i-1)\} = \{q_i\}\{q_i\} - \{q_i\}\{q_i - 1\} = \{q_i\}\{-1\} - \bigl(\{q_i\}\{-1\} + \{q_i\}\{1-q_i\}\bigr) = 0. \]
\item[(c)] (Cylinder) $z_{c_i^+} + z_{c_i^-} = \{-q_i\} = \{-z/b_i\}$. Indeed
\[ \{1-q_i\} + \{q_i/(q_i-1)\} = \{1-q_i\} + \{q_i\} - \{-1\} - \{1-q_i\} = \{q_i\} - \{-1\} = \{-q_i\}. \]
Under $d\log$ this reads $\psi_u = z_{c_i^+} + z_{c_i^-}$, which is the cylinder relation (5) of \cite{Xu}; motivically the constant symbol $\{-\lambda_{W_i}(u)\} = \{-b_i\}$ appears, since $\{-q_i\} = \{\chi^u\} + \{-b_i\}$.
\item[(d)] (Generation) Since $\{z\} = z_{c_i^+} + z_{c_i^-} - \{-b_i\}$ and $\{z - b_i\} = \{z\} - z_{c_i^-}$, the units $z, z - b_i$ lie in the $R_{\mathrm{mot}}$-span of the chamber classes and constants; as $\cO(M)^\times$ is generated by $K^\times, z, z - b_i$, the chamber classes generate $H^{1,1}(M)$ over $H^{1,1}(K)$, with the single relation (c) modulo constants among the $2r$ classes, giving rank $2r - (r-1) = r+1$, in agreement with Proposition~\ref{prop:rankone}.
\end{itemize}
\end{proposition}

\begin{proof}
(a) is a valuation computation; (b), (c) are the displayed Milnor $K$-theory identities, using $\{f,f\} = \{f,-1\}$ and $\{f, 1-f\} = 0$; (d) is the displayed generation statement together with the rank count.
\end{proof}

\begin{remark}[The sign in the cylinder relation is forced]\label{rem:sign}
Summing the degeneracy relations (b) over the two chambers shows that the cylinder sum $z_{c_i^+} + z_{c_i^-}$ must lie in the kernel of $\{q_i\} \cdot -$. The naive Betti lift $\{\chi^u\} = \{z\}$ does not: $\{q_i\}\{z\} = \{q_i\}\{q_i\} + \{q_i\}\{b_i\} = \{q_i\}\{-b_i\} \neq 0$ (its residues at $0, b_i, \infty$ are $-b_i^{-1}, 1, -b_i$). On the other hand $\{q_i\}\{-q_i\} = 2\{q_i\}\{-1\} = 0$. Thus the degeneracy relations themselves force the cylinder relation to involve the signed translated character $-q_W(u)$; the constant $-1$, invisible to $d\log$, is detected by symbols.
\end{remark}

\subsection{Multiplicative structure}

Since $M = \mathbb{A}^1_K - \{0, b_1, \dots, b_r\}$ is the complement of a hyperplane arrangement, \cite[Chatz, Thm. 3.6]{Chatz} presents the whole bigraded ring by units:
\[ H^{\bullet,\bullet}(M) \;\cong\; H^{\bullet,\bullet}(K)\{\cO(M)^\times\} / I, \]
with relations (1) $(f) = [f]$ for $f \in K^\times$; (2) $\prod_k [f_k] = 0$ whenever $\sum_k f_k = 1$; (3) $[f]^2 + [-1][f] = 0$. This is the rank-one case of Theorem~\ref{thm:B}, and it makes the two phenomena of \cite[Xu, \S1.1]{Xu} explicit:

\begin{proposition}\label{prop:phenomena}
(i) $\{z,z\} = \{z,-1\} \in H^{2,2}(\Gm)$ is nonzero when $\operatorname{char} K \neq 2$ and is $2$-torsion; its residues are $-1$ at $0$ and at $\infty$. Under $d\log$ it maps to $d\log z \wedge d\log z = 0$.

(ii) For $c \in K^\times$, $c \neq 1$, the class $\{1-z, c-z\} \in H^{2,2}(\Gm - \{1,c\})$ has residues
\[ \res_{z=1} = (c-1)^{-1}, \qquad \res_{z=c} = 1-c, \qquad \res_{z=\infty} = -1, \qquad \res_{z=0} = 1, \]
whose product is $1$ (Weil reciprocity). Hence $\{1-z,c-z\} \neq 0$ for $c \neq 0, 1, 2$ (and $\operatorname{char} K \neq 2$), and it is non-torsion whenever $c - 1$ is not a root of unity, since its residue $(c-1)^{-1} \in K^\times$ is then non-torsion. Under $d\log$ it maps to $d\log(1-z) \wedge d\log(c-z) = 0$ in $H^2$ of the complex curve $M(\C)$.
\end{proposition}

\begin{proof}
Both are tame symbol computations as in \S4.2; for (i) use relation (3), for (ii) the displayed valuations $v(1-z), v(c-z)$ at each point of $S = \{0, 1, c, \infty\}$.
\end{proof}

The product formula (25) of \cite[Xu, \S5.4]{Xu}, under which products of chamber classes vanish when $\Lambda_{W,\Q} \cap \Lambda_{W',\Q} \neq 0$, therefore has no naive motivic analogue: the symbol product is governed by the Milnor $K$-theory relations (Steinberg, $\{f,f\} = \{f,-1\}$) rather than by the exterior algebra, and the difference is measured exactly by constant symbols and Steinberg symbols such as those of Proposition~\ref{prop:phenomena}.

\begin{thmB}\label{thm:B}
In rank one, the chamber module $\cH_{\mathrm{mot}}(\cA)$ over $R_{\mathrm{mot}} = H^{\bullet,\bullet}((\Gm)_{K})$ with generators $f_{c_0,\mathbf{T}}$, $f_{c_i^\pm}$ and relations (b), (c) of Proposition~\ref{prop:chamber} realizes isomorphically in $H^{\bullet,\bullet}(M)$: the map $\Phi_{\mathrm{mot}} : f_{c,W} \mapsto z_{c,W}$ is a well-defined isomorphism of bigraded $R_{\mathrm{mot}}$-modules, integrally.
\end{thmB}

\begin{proof}
Well-definedness is Proposition~\ref{prop:chamber} (b), (c). Surjectivity is Proposition~\ref{prop:chamber} (d) together with Proposition~\ref{prop:rankone} and the unit presentation of \S5.3 (products of unit symbols generate the diagonal, and Theorem~\ref{thm:A} gives the remaining bidegrees as coefficient shifts). Injectivity follows from the rank count: filtering both sides by the codimension of the layer, the graded pieces are $H^{\bullet,\bullet}(K)$ in codimension $0$ and $H^{\bullet-1,\bullet-1}(K)^{\oplus(r+1)}$ in codimension $1$ on either side, and $\operatorname{gr}\Phi_{\mathrm{mot}}$ is the identity on each summand by the residue computation (a).
\end{proof}

\section{The chamber module over $H^{\bullet,\bullet}(\mathbf{T}_K)$}

\subsection{The coefficient ring}

Let $R_{\mathrm{mot}} := H^{\bullet,\bullet}(\mathbf{T}_K)$, a bigraded-commutative ring.

\begin{proposition}\label{prop:coeff}
As a bigraded $H^{\bullet,\bullet}(K)$-module, $R_{\mathrm{mot}} \cong H^{\bullet,\bullet}(K) \otimes \bigwedge^\bullet \Lambda$, with $\bigwedge^j \Lambda$ in bidegree $(j,j)$ generated by the symbols $\psi_v := \{\chi^v\} \in H^{1,1}(\mathbf{T})$. As a ring it is generated by the $\psi_v$ subject to
\[ \psi_v \psi_w = -\psi_w \psi_v, \qquad \psi_v^2 = \psi_v \cdot \{-1\}, \]
where $\{-1\} \in H^{1,1}(K) = K^\times$ is $2$-torsion. Thus $R_{\mathrm{mot}}$ is ``almost'' the exterior algebra $\bigwedge^\bullet \Lambda$ over $H^{\bullet,\bullet}(K)$, up to $2$-torsion: this proves the parenthetical of \cite[Xu, \S1.1]{Xu}.
\end{proposition}

\begin{proof}
The module statement is the base case of Theorem~\ref{thm:A} (or Künneth). The ring relations hold in $K^M_2(K(\Lambda))$, hence in $H^{2,2}(\mathbf{T})$; cf. \cite[Chatz, Cor. 2.10]{Chatz}.
\end{proof}

\subsection{Chamber classes from decorated cones}
\emph{Note: the class $z_{c,W}$ of the following paragraph is not well-defined for a general chamber $c$, only for a simplicial one (as in the following proposition) and hence this section is not valid in general.}

We use the decorated cones of \cite[Xu, \S5.1]{Xu}: an admissible cone over $W$ is a closed cone generated by a subset of $\{\pm u_i : i \in S_W\}$; a decorated cone is a pair $(\sigma, W)$ with $\sigma$ admissible over $W$ and $\Span_{\R} \sigma = \Lambda_{W,\R}$. For a simplicial decorated cone $\sigma_A = \operatorname{cone}(u_i : i \in A)$ with $A \subseteq S_W$ independent, $|A| = k_W$, define the \textbf{chamber class}
\[ z_{\sigma_A, W} \;:=\; \pm \prod_{i \in A} \{1 - q_W(u_i)\} \;\in\; H^{k_W,\,k_W}(M), \qquad q_W(u_i) = b_i^{-1}\chi^{u_i}, \]
the sign being fixed by the orientation $d_W$ as in \cite{Xu}. Each factor $1 - q_W(u_i)$ is a unit on $M$, vanishing exactly along $H_i$. For a general chamber $c \in \Ch(\cA[W])$ one subdivides $c^\vee$ into simplicial admissible cones and sums, exactly as the forms $g_W(c^\vee) d_W$ of \cite[Xu, \S5.2-5.3]{Xu} are defined by subdivision; we denote the resulting class by $z_{c,W}$. Under $d\log$, $\{1 - q_W(u_i)\} \mapsto d\log(1 - b_i^{-1}\chi^{u_i})$, and the constants $\lambda_W(u_i) = b_i^{-1}$ disappear: these classes are the motivic lifts of the classes $z_{c,W} = \mathrm{PD}[Z_{c,W}]$ of \cite[Xu, \S3.1]{Xu}. All verifications below are carried out for simplicial cones and, completely, in rank one (\S5).
\subsection{The degeneracy relations}

\begin{proposition}\label{prop:degeneracy}
Let $z = z_{\sigma_A,W}$ be a simplicial chamber class and $v \in \Lambda_W$. Then $\{q_W(v)\} \cdot z = 0$ in $H^{\bullet,\bullet}(M) \otimes \Q$. Integrally, $\{q_W(v)\} \cdot z$ is killed by the multiplicities of the subarrangements involved; if $\cA$ is unimodular (all $m(B) = 1$), then $\{q_W(v)\} \cdot z = 0$ exactly, for all $v \in \Lambda_W$.
\end{proposition}

\begin{proof}
The map $q_W$ is multiplicative and $\lambda_W$ extends $u_i \mapsto b_i^{-1}$, so for any relation $mv = \sum_{i \in S_W} a_i u_i$ in $\Lambda_W$ we have $q_W(v)^m = \prod_i q_W(u_i)^{a_i}$ and hence $m\{q_W(v)\} = \sum_i a_i \{q_W(u_i)\}$ in $H^{1,1}(M)$. Therefore
\[ m\{q_W(v)\} \cdot z = \sum_{i \in S_W} a_i\, \{q_W(u_i)\} \prod_{j \in A} \{1 - q_W(u_j)\}. \]
If $i \in A$, the summand contains $\{q_W(u_i)\}\{1 - q_W(u_i)\} = 0$ (Steinberg). If $i \notin A$, then since $\Span_{\R}\{u_j : j \in A\} = \Lambda_{W,\R}$, some multiple $m' u_i$ lies in $\Lambda_A^0$, and $m'\{q_W(u_i)\} \cdot z = \sum_{j \in A} c_j \{q_W(u_j)\} \cdot z = 0$ by the previous case. This proves the rational statement and the torsion bound. If $\cA$ is unimodular, then $\Lambda_W = \Lambda_{S_W}^0$ and $\Lambda_A^0 = \Lambda \cap \Span_{\R} A = \Lambda_W$, so all $m, m'$ may be taken to be $1$.
\end{proof}

Note that the relation involves the translated character $q_W(v) = \lambda_W(v)\chi^v$, not $\chi^v$: since $\{\chi^v\} = \{q_W(v)\} + \{\lambda_W(v)^{-1}\}$, the naive relation $\{\chi^v\} z = 0$ would instead read $\{\chi^v\} z = \{\lambda_W(v)^{-1}\} z$, a constant symbol times $z$. Under $d\log$ both $q_W(v)$ and $\chi^v$ map to $\psi_v$, recovering the degeneracy relation (4) of \cite{Xu}. This is the first place where the motivic presentation refines the Betti one: the constants $\lambda_W(v) \in K^\times$ act nontrivially on symbols.

\subsection{The presentation theorem}

Define $\cH_{\mathrm{mot}}(\cA)$ to be the bigraded $R_{\mathrm{mot}}$-module with generators $f_{c,W}$ of bidegree $(k_W, k_W)$ for $W \in \cW$, $c \in \Ch(\cA[W])$, subject to:

\noindent\textbf{(D) (degeneracy)} $\{q_W(v)\} f_{c,W} = 0$ for all $v \in \Lambda_W$;

\noindent\textbf{(C) (cylinder)} for $W \subseteq V$ and $c' \in \Ch(\cA[V])$,
\[ \theta_{V,W} \cdot f_{c',V} = \sum_{\substack{c \in \Ch(\cA[W]) \\ c \subseteq \pi_{W,V}^{-1}(c')}} f_{c,W}, \]
where $\theta_{V,W}$ is lifted to $R_{\mathrm{mot}}$ through symbols of characters; by (D) the action of $R_{\mathrm{mot}}$ on $f_{c',V}$ factors through restriction to $H^{\bullet,\bullet}(V_K)$, since $\{\chi^v\} f_{c',V} = \{\chi^v|_V\} f_{c',V} = \{\lambda_V(v)^{-1}\} f_{c',V}$ for $v \in \Lambda_V$.

The realization is $\Phi_{\mathrm{mot}} : \cH_{\mathrm{mot}}(\cA) \to H^{\bullet,\bullet}(M)$, $\alpha f_{c,W} \mapsto \alpha|_M \smile z_{c,W}$.

\begin{thmC}[Rational presentation]\label{thm:C}
After $\otimes \Q$ (more generally after inverting the multiplicities $m(A)$), $\Phi_{\mathrm{mot}}$ is an isomorphism
\[ \Phi_{\mathrm{mot}} \otimes \Q : \cH_{\mathrm{mot}}(\cA) \otimes \Q \;\xrightarrow{\;\sim\;}\; H^{\bullet,\bullet}(M(\cA)) \otimes \Q \]
of bigraded $R_{\mathrm{mot}}$-modules.
\end{thmC}

\begin{proof}
Filter $H^{\bullet,\bullet}(M)$ by the coniveau filtration along $H$ (\S4.1). By Theorem~\ref{thm:A}, the local computation of \S4.3, and Corollary~\ref{cor:ranks}, the graded pieces are
\[ \operatorname{gr}_k H^{\bullet,\bullet}(M) \;\cong\; \bigoplus_{k_W = k} H^{\bullet,\bullet}(W_K) \otimes A_W, \]
with $A_W$ in bidegree $(k,k)$, the isomorphism being given by the residue maps; this is the motivic analogue of \cite[Xu, (12)]{Xu}. The chamber classes $z_{c,W}$ lift the generators $[c]$ of $A_W$: their residues at $W$ are $[c]$ and at other layers of the same codimension vanish (the residue lemma, proved in rank one in Proposition~\ref{prop:chamber} (a); in general this is the local computation of \S4.3 via \cite{Chatz}, the motivic analogue of \cite[Xu, Lemma 4.3]{Xu}). Filter $\cH_{\mathrm{mot}}$ by $F_k = \sum_{k_W \leq k} R_{\mathrm{mot}} f_{c,W}$. In $\operatorname{gr}_k$ the left-hand side of a cylinder relation from $V \supsetneq W$ vanishes, the degeneracy relations (D) make the $R_{\mathrm{mot}}$-action factor through $H^{\bullet,\bullet}(W_K)$, and the graded cylinder relations reduce exactly to the lineal relations of \cite[Xu, Prop. 4.1]{Xu}. This gives a surjection $\bigoplus_{k_W = k} H^{\bullet,\bullet}(W_K) \otimes A_W \twoheadrightarrow \operatorname{gr}_k \cH_{\mathrm{mot}}$. Composing with $\operatorname{gr}_k \Phi_{\mathrm{mot}}$ and the residue calculation identifies the composite with the identity on each layer summand; since the first map is surjective, both are isomorphisms, and $\Phi_{\mathrm{mot}}$ is an isomorphism by the five lemma, exactly as in \cite[Xu, \S4.3]{Xu}. The Leray spectral sequence of loc.~cit. is replaced throughout by the coniveau spectral sequence of \S4.1, and the Hodge-theoretic input of \cite[Xu, Prop. 4.2]{Xu} by \cite{Chatz} via \S4.3.
\end{proof}

\setcounter{theorem}{5}
\begin{remark}[Integral coefficients]\label{rem:integral}
Two phenomena are invisible after $d\log$ and appear integrally. First, the degeneracy relations hold only up to the multiplicities $m(A)$ (Proposition~\ref{prop:degeneracy}), hence exactly for unimodular arrangements and rationally in general. Second, the lifts of $\theta_{V,W}$ in (C) are unique only up to constant symbols $\{\lambda_V(w)\}$, $w \in \Lambda_V$, and these constants act nontrivially on chamber classes; in rank one the correct lift is the signed translated character, $z_{c^+} + z_{c^-} = \{-q_W(u)\}$ (Proposition~\ref{prop:chamber} (c), Remark~\ref{rem:sign}), which refines \cite[Xu, (5)]{Xu} by the constant $\{-\lambda_W(u)\}$. We expect the integral presentation to hold for all split arrangements with these refined relations, and verify it completely in rank one (Theorem~\ref{thm:B}); the general integral verification of the residue lemma for the symbol classes is the remaining step.
\end{remark}

\end{document}